\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.05in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Stringy poles and negative Hodge numbers in symmetric powers},
pdfauthor={Taejun Kim}}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Est}{E_{\mathrm{st}}}
\newcommand{\den}{\operatorname{den}}
\newcommand{\pr}{\mathrm{prim}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\sS}{\mathfrak S}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\title{Stringy poles and negative Hodge numbers in symmetric powers}
\author{Taejun Kim}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We determine the reduced denominator of the stringy \(E\)-function of
every symmetric power of \(V(sg+h)\subset\PP^{d+1}\) for even \(d\ge4\)
and \(2\le\deg g=\deg h-1<d\) with smooth complete intersections
\(V(g)\) and \(V(g,h)\) in \(\PP^d\). In discrepancy one (\(\deg g=d-1\)), the \(n\)-th symmetric
power has reduced denominator
\(D_n(uv)=\prod_{k=1}^n\Phi_{2k}(uv)^{\lfloor n/k\rfloor}\); an extremal
Hodge bidegree proves that each pole survives, and poles persist on
positive rational rays \((u,v)=(\lambda y,y/\lambda)\). Clearing
\(D_n(uv)\) by a product of projective spaces requires minimum dimension
\(n^2\) (uniquely attained by \(\prod_{b=1}^n\PP^{2b-1}\)), whereas among
all smooth projective factors of this fixed symmetric power, the
minimum is \(\deg_t D_n\), attained by a product of Lagrangian Grassmannians.
A second coefficient row yields an explicit negative stringy Hodge
number for every \(n\ge1\) after taking the product with any connected
Hodge-diagonal smooth projective clearing factor, in particular the
optimal factor. Before clearing, that signed Taylor row alternates in
sign, and every pole has a witnessing row with infinitely many sign
changes.
\end{abstract}

\section{The denominator problem}\label{sec:intro}
Which poles predicted by the cycle formula survive after reduction?
Work over \(\C\). Write \(E\) for the compactly supported Hodge--Deligne
polynomial, with sign \((-1)^i\) on \(H_c^i\). Put \(t=uv\),
\(P_a(t)=\sum_{i=0}^a t^i\), and let \(\Phi_m\) be the \(m\)-th
cyclotomic polynomial. We write \(\den\) for the reduced denominator
in \(\Q[u,v]\) or in one variable, normalized to have constant term one.

Fix even \(d\ge4\) and \(2\le e<d\). Let \(g,h\) be forms of
degrees \(e,e+1\) in \(x_0,\ldots,x_d\). Assume that \(Z=V(g)\) and
\(W=V(g,h)\) in \(\PP^d\) are smooth of codimensions one and two.
With \(s\) an additional homogeneous coordinate, we study
\[
 X_{d,e}=V(sg(x)+h(x))\subset\PP^{d+1},\qquad Y_{0,d}=X_{d,d-1}.
\]
Blowing up the unique singular point gives discrepancy \(d-e\)
(Proposition~\ref{prop:seed}). For the symmetric powers we use the notation
\[
 S_n(X;u,v)=\Est(\Sym^n X;u,v),\qquad S_0=1,
 \qquad \Sym^n X=X^n/\sS_n .
\]

\begin{theorem}[Discrepancy one]\label{thm:main}
For \(Y_{0,d}\) as above and every \(n\ge1\),
\begin{equation}\label{eq:D}
 \den S_n(Y_{0,d};u,v)= D_n(t)
 :=\prod_{k=1}^n\Phi_{2k}(t)^{\lfloor n/k\rfloor}.
\end{equation}
More precisely, put \(x=u,\ v=t/x\). For \(1\le k\le n\), let
\(\zeta\) be any primitive \(2k\)-th root of unity and write
\(n=qk+r,\ 0\le r<k\).
Put \(b=\binom{2d-3}{d}\) and \(c=\binom{2d-2}{d}\).
The limit below has \(x\)-degree \(n(d-2)-qk\) and leading
coefficient given by
\begin{equation}\label{eq:witness}
 [x^{n(d-2)-qk}]\lim_{t\to\zeta}(1+t^k)^q S_n(Y_{0,d};x,t/x)
 =\frac{b^q}{k^q q!}\binom{c+r-1}{r}\zeta^r .
\end{equation}
\end{theorem}

\begin{example}[Loss of \(\Phi_4\)]\label{ex:quad}
The input denominator alone does not determine which poles survive.
Let \(V\) be a smooth quadric fourfold and take
\(X=Y_{0,4}\times V\) \emph{before} forming the symmetric cube.
The cell decomposition gives
\[
 E(V)=P_4(t)+t^2=(1+t^2)(1+t+t^2).
\]
The product resolution gives \(F=\Est(X)=\Est(Y_{0,4})E(V)\).
Since \(E(V)|_{t=-1}=2\), both inputs have denominator \(1+t\).
Yet
\[
 \den S_3(Y_{0,4})=\Phi_2^3\Phi_4\Phi_6,\qquad
 \den S_3(X)=\Phi_2^3\Phi_6 .
\]
Indeed, put \(F_j=F(u^j,v^j)\). Proposition~\ref{prop:cycle}
in dimension eight gives
\[
 S_3(X)=F^3/6+FF_2/2+F_3/3+t^4F^2+t^8F .
\]
Only \(FF_2/2\) can have a pole at \(t=\pm i\), and the zero of
\(E(V)\) in \(F\) cancels the simple pole of \(F_2\).
Only \(F^3/6\) has order three at \(-1\), and only \(F_3/3\) has
a pole at a primitive sixth root of unity. These poles survive since the
substitution \(x\mapsto x^j\) preserves nonzero Laurent polynomials.
\end{example}

For \(Y_{0,d}\) the same pole orders as in \eqref{eq:D} hold on
\(u=\lambda y,\ v=y/\lambda\) for
\(\lambda\in\Q_{>0}\), with \(\Phi_{2k}(t)\) replaced by
\(\Phi_{4k}(y)\). Setting \(v=1\) removes every pole
(Section~\ref{sec:ray}). For \(X_{d,e}\) we obtain an exact formula
depending on \(\gcd(m,d-e+1)\) at roots of unity of order \(m\)
(Theorem~\ref{thm:general}). Section~\ref{sec:limits} gives a
quartic with a nodal tangent cone and a simple pole at a primitive
cube root of unity already for \(n=1\).

\paragraph{Relation to earlier formulas.}
Batyrev defines the stringy \(E\)-function by a resolution sum and
proves its independence of the resolution
\cite[Definition~3.1 and Theorem~3.4]{Bat}.
For general forms, \(Y_{0,d}\) is the \(m=0\) member of Dais's
Construction~1.2 \cite{Dais}, where \(m\) records the dimension
of the singular locus. We use only the smoothness and dimension
conditions above. Dais computes the discrepancy-one resolution data and the stringy
polynomials of \(Y_{m,d}\times(\PP^1)^s\) \cite[Theorem~3.2]{Dais}.
Our case \(n=1\) with factor \(\PP^1\) is in that family.
For \(n\ge2\) we form the symmetric power before clearing the denominator.
Mozgovoy gives the series of stringy motives of symmetric powers of
a smooth complex variety of dimension at least two
\cite[Theorem~1]{Moz}. Borisov and Libgober give the elliptic genus
series for symmetric quotients of klt pairs \cite[Theorem~6.1]{BL}.
Their orbifold cusp formula \cite[Proposition~3.14]{BL} yields
\(y^{-\dim X/2}E_{\mathrm{orb}}(X,E,G;y,1)\) in their notation.
The specialization \(v=1\) loses all the poles in \eqref{eq:D}.

We use Yasuda's comparison theorem \cite{Yas} to obtain the cycle
series with both Hodge variables for singular inputs. Our main
question concerns cancellation in its coefficients. At a primitive
\(2k\)-th root of unity the maximal pole in discrepancy one is controlled by
the entire coefficient of degree \(r=n\bmod k\)
(Lemma~\ref{lem:res}). An extremal Hodge term proves nonvanishing for
the family above (Lemma~\ref{lem:top}). We then determine the least
dimension of a product of projective spaces that clears \(D_n\)
after forming the symmetric power (Theorem~\ref{thm:minimum}).
Allowing all smooth projective factors lowers the minimum from
\(n^2\) to \(\deg D_n\) (Corollary~\ref{cor:smooth-minimum}).

The pole calculation has a sign counterpart. In Section~\ref{sec:sign}
we compute the entire coefficient row one step below the maximum
Hodge difference. Before clearing it alternates in sign; after
clearing by any connected Hodge-diagonal smooth projective factor
(including the optimal factor), it yields an explicit strictly negative
stringy Hodge number (Theorem~\ref{thm:negative}), whereas a
non-Hodge-diagonal clearing factor can remove all negative entries.
We also show that every pole-witnessing row of Theorem~\ref{thm:main}
has infinitely many sign changes in its Hodge-signed Taylor expansion
(Proposition~\ref{prop:poles-sign}). This separates poles, signed
Taylor coefficients, and genuine polynomial stringy Hodge numbers.

\section{The cycle formula for a singular input}\label{sec:geom}
For a log resolution \(f:M\to X\) with simple normal crossings
exceptional divisor \(\bigcup D_i\), write
\(A=K_M-f^*K_X=\sum_i a_iD_i\) and let \(D_I^\circ\) be the locus
lying on exactly the components indexed by \(I\). For Gorenstein
canonical \(X\), \(a_i\) are nonnegative integers and
\begin{equation}\label{eq:bat}
 F(u,v)=\Est(X;u,v)=\sum_I E(D_I^\circ;u,v)
                 \prod_{i\in I}\frac{t-1}{t^{a_i+1}-1}.
\end{equation}

\begin{proposition}\label{prop:cycle}
Let \(X\) be a normal irreducible quasi-projective complex Gorenstein canonical
variety of even dimension \(d\ge2\). Then \(\Sym^n X\) is Gorenstein
canonical for every \(n\ge1\). In \(\Q(u,v)[[z]]\) one has
\begin{equation}\label{eq:cycle}
 \sum_{n\ge0} S_n(X;u,v)z^n
  =\exp\left(\sum_{\ell,j\ge1}
       \frac{t^{dj(\ell-1)/2}}{j} F(u^j,v^j) z^{\ell j}\right).
\end{equation}
\end{proposition}

\begin{proof}
We follow the arXiv numbering of \cite{Yas} and fix \(n\ge1\).
Choose \(f\) projective, so \(M\) is quasi-projective.

\smallskip\noindent\emph{The coarse quotient.}
The finite quotient \(T=X^n/\sS_n\) is normal. The complement of
the distinct smooth tuples in \(X^n\) has codimension at least two,
since \(X\) is normal and each pairwise diagonal has codimension
\(d\). The quotient is \'etale on this open set. Near the support
of any zero-cycle choose a single trivialization of \(\omega_X\).
Indeed, the finite support lies in an affine open by quasi-projectivity,
and a line bundle over the semilocal ring there is free; clearing
denominators yields a trivialization on an open neighborhood \(U_0\subset X\)
of the support. The resulting external volume form on smooth tuples
in \(U_0^n\) transforms by \(\operatorname{sgn}(\sigma)^d=1\).
It descends on distinct smooth tuples and trivializes the reflexive
canonical sheaf on the open neighborhood \(U_0^n/\sS_n\subset T\)
across the omitted set of codimension at least two. Thus \(K_T\)
is Cartier and pulls back to \(K_{X^n}\) for compatible divisors.

For Cohen--Macaulayness, localize the finite cover at a closed
point of \(T\). A system of parameters downstairs is a system of
parameters at every point above it by finiteness and equality of
dimensions. It is regular there because \(X^n\) is Cohen--Macaulay.
Averaging splits the inclusion of the local ring into the semilocal
algebra as a module map, also after reduction by each initial
segment of the parameters. Thus the sequence is regular downstairs,
so \(T\) is Cohen--Macaulay and hence Gorenstein.

\smallskip\noindent\emph{Comparison of pairs.}
Consider the smooth Deligne--Mumford stack
\[
 \mathcal M=[M^n/\sS_n]\xrightarrow{\ \pi\ } T,\qquad
 B|_{M^n}=-\sum_{\nu=1}^n\operatorname{pr}_{\nu}^* A .
\]
The invariant divisor descends along the finite \'etale atlas.
The map \(\pi\) is of finite type and separated (the diagonal of
\(\mathcal M\) is finite and \(T\) is separated, so the relative
diagonal is finite). It is universally closed since, after any base
change, the inverse image of a closed set under the surjective atlas
has the same image in the base, and \(M^n\to T\) is proper.
Over distinct points in the isomorphism locus of \(f\), the action
is free and \(\pi\) is an isomorphism. Thus \(\pi\) is proper and
birational in the sense of \cite[Definition~3.36]{Yas}. It is tame
in characteristic zero \cite[Definition~3.34]{Yas}, although for
\(n\ge2\) stabilizers on the diagonal make it nonrepresentable.

Pullback to the atlas and the formula for \(K_{X^n}\) give
\[
 K_{\mathcal M}+B=\pi^*K_T .
\]
Both \((\mathcal M,B)\) and \((T,0)\) are therefore log
Deligne--Mumford stacks in \cite[\S4.5]{Yas}, which allows negative
divisor coefficients. Take the entire spaces as the two constructible
loci. Theorem~4.19 there requires proper birational maps from a common
smooth stack with equal log canonical pullbacks and equal inverse
images of the loci. The identity and \(\pi\) meet these conditions.
Representability enters the resolution test in Definition~4.17,
and is not required of the maps in Theorem~4.19. Hence the invariants
of Definitions~4.1 and~4.16 satisfy
\[
 \Sigma(T,0)=\Sigma(\mathcal M,B)
 =\int_{\mathcal J_\infty\mathcal M}
     \mathbb L^{\,I_B+\operatorname{sh}_{\mathcal M}}\,d\mu_{\mathcal M},
\]
where \(I_B\) is the order of \(B\) and \(\operatorname{sh}_{\mathcal M}\)
is the shift (denoted \(s_{\mathcal M}\) in \cite{Yas}). On the atlas the support has simple normal crossings and
all coefficients are \(\le0\). The atlas criterion following
Definition~4.17 and Proposition~4.18 give finiteness on the right,
then klt singularities on the left. Since \(K_T\) is Cartier,
its discrepancies are integral, hence nonnegative.

We pass first to coarse spaces and then to the compactly supported
Hodge realization \cite[Propositions~3.12 and~3.14]{Yas}, sending
\(\mathbb L\) to \(t\). In particular a quotient stratum contributes
the \(E\)-polynomial of its coarse quotient, with no additional
division by the group order. On a scheme log resolution of \(T\)
the shift is zero. The ordinary contact sum computed below gives
\eqref{eq:bat} for that resolution, identifying the left side with
\(S_n(X;u,v)\).

\smallskip\noindent\emph{One cycle of a twisted jet.}
Fix a generator of \(\mu_L\). By \cite[Proposition~2.8]{Yas},
a sector at level \(N\) is specified up to conjugacy by the image
\(\sigma\in\sS_n\) of this generator under an injection
\(\mu_L\hookrightarrow\sS_n\). Thus \(L\) is the order of
\(\sigma\). As \(L\) varies we count each cycle type once.
We take equivariant jets on the cover
\(\C[s]/(s^{LN+1})\) modulo the centralizer of \(\sigma\).
For an \(\ell\)-cycle, the first entry is invariant under the
\(\ell\)-th power of the generator. The invariant subring is
\(\C[w]/(w^{\ell N+1})\), where \(w=s^{L/\ell}\). This entry is
an ordinary \(\ell N\)-jet \(\gamma(w)\) on \(M\), and the other
entries are its rotations. Conversely these data give the whole
block. Smoothness lets each representative jet lift to an arc,
which gives an equivariant lift by the same construction.

Write \(\gamma\) also for the lifted arc and suppose
\(c_i=\ord_w\gamma^*D_i\) is finite. Add orders on the untruncated
cover. The sum of the copies of \(D_i\) on this block has normalized order
\[
   L^{-1}\ell(L/\ell)c_i=c_i
   \qquad\text{\cite[Definition~3.39]{Yas}}.
\]
For instance, a transposition alone gives
\((\gamma(s),\gamma(-s))\), both entries centred at the same point
of \(M\). If a local equation \(y_i\) of \(D_i\) pulls back to
\(s^{c_i}\) times a unit, the product of its two pullbacks has order
\(2c_i\) on the cover. Division by two gives boundary weight
\(t^{-a_i c_i}\). The transposition has \(d\) negative tangent
eigenvalues and shift \(d/2\). In general each \(\ell\)-th root
occurs \(d\) times on the tangent block, giving shift
\(\delta_\ell=d\sum_{j=1}^{\ell-1}(1-j/\ell)=d(\ell-1)/2\)
by \cite[\S3.9]{Yas}.

\smallskip\noindent\emph{Finite contact strata.}
Fix a cutoff \(C\), retain \(0\le c_i\le C\) on every block, and
take \(N>C\). The individual contacts are then detected on the
representative jets. Write \(I=\{i:c_i>0\}\) and \(J_{\ell,\mathbf c}\)
for the corresponding jet stratum before rotations. Over
\(D_I^\circ\) its fibre is
\[
  (\C^\times)^{|I|}\times\mathbb A^{\ell Nd-\sum_i c_i}.
\]
Indeed, on a Zariski open chart \(U\subset M\) carrying \'etale normal
crossings coordinates \(U\to\mathbb A^d\), the base point and the
coordinate jets determine the jet uniquely, giving a Zariski-local
trivialization of \(J_{\ell,\mathbf c}\) over \(U\cap D_I^\circ\).
In each normal direction the coefficients of orders \(1,\ldots,c_i-1\)
vanish and the coefficient of order \(c_i\) is nonzero. Covering
\(D_I^\circ\) by such Zariski charts on a stratification gives the
asserted product for \(E\).
The measure factor \(t^{-Nnd}\) of
\cite[Definition~3.16 and Lemma~3.18]{Yas}
splits as \(t^{-\ell Nd}\) per block. Thus before the shift we obtain
\begin{equation}\label{eq:contact}
 t^{-\ell Nd-\sum_i a_i c_i} E(J_{\ell,\mathbf c})
 = E(D_I^\circ)(t-1)^{|I|}t^{-\sum_i(a_i+1)c_i}.
\end{equation}
Denote the sum of the right side over the retained vectors by
\(F_C\). It is independent of \(N\) and \(\ell\).

\smallskip\noindent\emph{Rotations and permutations.}
If there are \(m_\ell\) cycles of length \(\ell\), the corresponding
centralizer factor is \(\mu_\ell^{m_\ell}\rtimes\sS_{m_\ell}\).
First quotient each \(J_{\ell,\mathbf c}\) by rotations.
For any finite quotient the rational compactly supported cohomology
of the quotient is the invariant part, compatibly with mixed Hodge
structures, by finite pushforward and averaging. The rotations extend
to \(w\mapsto aw\), \(a\in\C^\times\), preserving the stratum.
A path from \(1\) to \(a\) gives a proper homotopy, as the inverse
actions along the compact path take compact sets into a common compact
set. Thus rotations act trivially, and \eqref{eq:contact} is unchanged.

Next fix the multiset of contact vectors of the cycles of each length.
The permutation group acts transitively on the assignments of that
multiset to the cycles. Each assignment is open and closed within
their union, since specialization can only increase individual contacts
and the total is fixed. Quotienting therefore gives a product of
ordinary symmetric powers of rotation quotients. A vector occurring
\(h\) times contributes the \(h\)-th symmetric power. All these
strata and finite quotients are quasi-projective.

For a stratum \(U\) with weight \(t^b\) per copy, the series of
these symmetric powers is
\[
 \sum_{h\ge0}t^{bh}E(\Sym^h U)w^h
 =\exp\left(\sum_{j\ge1}t^{bj}E(U;u^j,v^j)w^j/j\right)
\]
by \cite[Corollary~2 and the paragraph after Corollary~3]{MSS}.
In the graded K\"unneth formula a \(j\)-cycle contributes to the
trace on a repeated basis class of degree \(i\) with permutation
sign \((-1)^{i(j-1)}\). The cohomological sign is \((-1)^{ij}\).
Their product is \((-1)^i\), even when \(j\) is even. Thus the
ordinary Adams substitution multiplies both Hodge indices by \(j\)
and retains the sign of the original class. The weight here has
\(b=\delta_\ell-\ell Nd-\sum_i a_i c_i\).

\smallskip\noindent\emph{Removing the cutoff.}
Set \(w=z^\ell\). By \eqref{eq:contact}, multiplication over the
retained vectors for length \(\ell\) gives
\[
 \exp\left(\sum_{j\ge1}
   t^{j\delta_\ell} F_C(u^j,v^j)z^{\ell j}/j\right).
\]
In the product over \(\ell\), the coefficient of \(z^n\) sums
the truncated contributions of all sectors of \(\mathcal M\).
Arcs contained in a divisor are negligible
\cite[Proposition~3.24]{Yas}. Including the shift, the normalized
dimension of a block in \eqref{eq:contact} is
\[
 d+\delta_\ell-\sum_i(a_i+1)c_i
 \ \le\ \ell d-\sum_i c_i .
\]
For any larger contacts we compute at a sufficiently high jet
level, using the same formula. Summing over all blocks \(\alpha\) and
divisor components \(i\) in degree \(n\), every finite-contact stratum
(also after finite quotients) has normalized dimension at most
\(nd-\sum_{\alpha,i} c_{\alpha,i}\), and its Hodge weights are at most
twice its normalized dimension. Every stratum omitted at cutoff \(C\)
thus has normalized dimension at most \(nd-C-1\), and only finitely
many contact tuples satisfy \(nd-\sum_{\alpha,i} c_{\alpha,i}\ge M\)
for any threshold \(M\). This proves convergence in the weight completion. Each coefficient on the series side uses
only finitely many products and substitutions, and the \(j\)-th
substitution multiplies weights by \(j\). Hence the limit can be
taken there as well. In the ordinary contact sum each positive
contact gives
\[
 (t-1)\sum_{c\ge1}t^{-(a_i+1)c}=\frac{t-1}{t^{a_i+1}-1}.
\]
Thus \(F_C\to F\) by \eqref{eq:bat}, and the same calculation on
the scheme resolution of \(T\) gives the claimed realization of
\(\Sigma(T,0)\). In each degree clearing the finitely many
denominators leaves an equality of Laurent polynomials, which
embed in the weight completion. This proves \eqref{eq:cycle}.
\end{proof}

In particular \(S_1=F\) and
\begin{equation}\label{eq:square}
 S_2=\frac{F(u,v)^2+F(u^2,v^2)}2+t^{d/2}F(u,v).
\end{equation}
The fraction comes from the two length-one cycles in the identity
sector. The last term comes from the single transposition.
If one writes \(H(u,v)=F(-u,-v)\) and evaluates \(S_n\) at
\((-u,-v)\), the corresponding Adams term is
\(H((-1)^{j+1}u^j,(-1)^{j+1}v^j)\), with unchanged powers of \(t\).

\section{Which terms can contribute to the leading pole?}\label{sec:formal}
We now work formally. For \(F(u,v)=B(u,v)/P_a(uv)\) with \(B\in\Q[u,v]\)
and \(a\ge1\), define \(S_n\) by \eqref{eq:cycle} for even
\(d\ge2\). Write \(\widehat F(x,t)=F(x,t/x)\), and use hats similarly
for \(S_n,B\). These are Laurent polynomials in \(x\) over \(\Q(t)\).
The expansion indexed by nonnegative integers \(h_{\ell j}\) is
\begin{equation}\label{eq:array}
 \widehat S_n=\sum_{\sum\ell j h_{\ell j}=n}
   \prod_{\ell,j}
   \frac{1}{h_{\ell j}!}
   \left(\frac{t^{dj(\ell-1)/2}\widehat F(x^j,t^j)}{j}
   \right)^{h_{\ell j}} .
\end{equation}
Here \(\ell\) is a cycle length of the original permutation.
Among its \(m_\ell=\sum_j j h_{\ell j}\) cycles of this length,
\(h_{\ell j}\) counts the \(j\)-cycles in the permutation used for
averaging over \(\sS_{m_\ell}\).

\begin{lemma}\label{lem:res}
Let \(\zeta\in\C^\times\) be a primitive \(m\)-th root of unity and put \(g_m=\gcd(m,a+1)\).
If \(g_m=1\) there is no pole. Otherwise set \(k=m/g_m\)
and \(n=qk+r\), \(0\le r<k\). Then the pole order is at most \(q\),
and
\begin{equation}\label{eq:res}
 \left.P_a(t^k)^q\widehat S_n(x,t)\right|_{t=\zeta}
 =\frac{\widehat B(x^k,\zeta^k)^q}{k^q q!}
                         \widehat S_r(x,\zeta).
\end{equation}
For the coefficient of \((t-\zeta)^{-q}\), multiply the right side by
\(\bigl(\zeta(\zeta^k-1)/(k(a+1))\bigr)^q\).
\end{lemma}

\begin{proof}
Since \(P_a(t^j)=(t^{j(a+1)}-1)/(t^j-1)\), it vanishes precisely if
\(m\mid(a+1)j\) and \(m\nmid j\), and its zero is simple.
For \(g_m>1\) this says \(j=kh\) with \(g_m\nmid h\).
Each potentially polar factor costs at least \(k\) in \(z\)-degree.
The unique one costing \(k\) has \((\ell,j)=(1,k)\), and every other
one costs at least \(2k\). Thus an array with \(q\) such factors must
have \(h_{1k}=q\). Its remaining entries form an arbitrary array of
degree \(r\), all regular. Conversely all these arrays attain the
maximal count. The contribution of each to the normalized value is
\(\widehat B(x^k,\zeta^k)^q/(k^q q!)\) times its residual product in
\eqref{eq:array} at \(\zeta\). Summation proves \eqref{eq:res}.
For the change of parameter, differentiation gives
\[
 \left.\frac{d}{dt}P_a(t^k)\right|_{t=\zeta}
 =\frac{k(a+1)}{\zeta(\zeta^k-1)} .\qedhere
\]
\end{proof}

For example, at \(n=5,\ k=3,\ a=1\), the residual factor is the
sum of all three terms of \eqref{eq:square} at \(u=x,\ v=\zeta/x\).
Keeping just one of them cannot justify sharpness. In
Example~\ref{ex:quad} it is the degree-one residual factor that
vanishes at the primitive fourth roots.

\begin{lemma}\label{lem:top}
Suppose the highest \(x\)-power in \(\widehat F\) is \(x^\Gamma\),
with \(\Gamma>0\) and coefficient \(c t^\beta\) for an integer \(c>0\)
and an integer \(\beta\). Then
\[
 [x^{r\Gamma}]\widehat S_r(x,t)=\binom{c+r-1}{r}t^{\beta r},
 \qquad \deg_x\widehat S_r=r\Gamma .
\]
Consequently \(\widehat S_r(x,\zeta)\ne0\) for \(0\le r<k\) in
Lemma~\ref{lem:res}.
\end{lemma}
\begin{proof}
An array of degree \(r\) contributes at most
\(\Gamma\sum_{\ell,j}j h_{\ell j}\), strictly below \(r\Gamma\) if
any \(\ell>1\) occurs. For \(\ell=1\) all Adams indices are allowed.
The generating function of the highest coefficients is
\(\exp(\sum_{j\ge1}c t^{\beta j}z^j/j)=(1-t^\beta z)^{-c}\).
All terms of degree \(r<k\) are regular at the root under consideration.
\end{proof}

For \(F\) as in this section, if \(P_a\) is the exact input denominator, then
\(\widehat B(x^k,\zeta^k)\ne0\) whenever \(g_m>1\).
Indeed, \(\zeta^k\) is a nontrivial \((a+1)\)-st root of unity, and
\(x\mapsto x^k\) is injective on Laurent polynomials. To see why
these tests give the reduced denominator in \(\Q[u,v]\), localize
at \(u\) and use \(\Q[u^{\pm1},v]=\Q[x^{\pm1},t]\).
Here every \(\Phi_m(t)\) is prime, and its pullback
\(\Phi_m(uv)\) has no factor \(u\), so remains prime before
localization. Equivalently the quotient for \(m>1\) is
\(\Q(\zeta)[x^{\pm1}]\). The original denominators are products of
\(P_a(t^j)\), so there are no coordinate-axis poles or other factors.

\section{The isolated hypersurface}\label{sec:dais}
\begin{proposition}\label{prop:seed}
The variety \(X_{d,e}\) is normal, Gorenstein and terminal, with its
only singularity at \([1:0:\cdots:0]\). For \(a=d-e\),
\begin{equation}\label{eq:seed}
 F=\Est(X_{d,e})=P_d(t)+tE(W)-\frac{t P_{a-1}(t)}{P_a(t)}E(Z).
\end{equation}
\end{proposition}
\begin{proof}
The forms are coprime, so the polynomial linear in \(s\) is
irreducible. A singularity away from the vertex would require
\(g=h=0\) and \(s\,dg+dh=0\), excluded by transversality.
Multiplicity at the vertex is \(e\ge2\). Normality follows by
Serre's criterion, and the hypersurface is Gorenstein.

Blow up the vertex. Over \(\PP^d\) the strict transform in the
ambient blowup has fibre equation \(s g(\xi)+\rho h(\xi)=0\)
in local homogeneous coordinates \([s:\rho]\), where \(x=\rho\xi\).
It is a graph off \(W\) and a projective line bundle over \(W\)
upon restriction. It is smooth along these fibres by independence of
\(dg,dh\). Its exceptional divisor is \(Z\), cut out by \(\rho=0\).
Adjunction gives discrepancy \(d-e=a>0\), proving terminality.
For the resolution \(M\), additivity gives \(E(M)=P_d+tE(W)\).
Substitution into \eqref{eq:bat} gives \eqref{eq:seed}.
For general forms with \(e=d-1\) this agrees with
\cite[Theorem~3.2, (3.3)--(3.5)]{Dais} at \(m=0\) after dividing
out the projective-line factors.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Set \(e=d-1\), so that \(a=1\). The coefficient of \(x^i\) after
\(v=t/x\) records Hodge difference \(p-q=i\).
Weak Lefschetz and duality leave only middle primitive cohomology
off the diagonal for the complete intersections \(W,Z\).
By adjunction \(K_W=\OO_W(d-2)\), hence
\[
 h^{d-2,0}(W)=h^0(\PP^d,\OO(d-2))=\binom{2d-2}{d}=c .
\]
The restriction is an isomorphism by the Koszul sequence, since both
degrees exceed \(d-2\) and intermediate line bundle cohomology on
\(\PP^d\) vanishes. On \(Z\), adjunction gives \(K_Z=\OO_Z(-2)\)
and the first nonzero primitive pair satisfies
\[
 h^{d-2,1}(Z)=\binom{2d-3}{d}=b
\]
by \cite[\S5, Subcase~1C and (A.7)]{Dais}, or by the calculation in
Lemma~\ref{lem:hodge} below. The primitive terms of \(Z\) have odd
total degree \(d-1\), and those of \(W\) even total degree \(d-2\).
It follows from \eqref{eq:seed} that
\begin{equation}\label{eq:two}
 \widehat F(x,t)=ct\,x^{d-2}
             +\frac{bt^2}{1+t}x^{d-3}
             +\text{terms of lower \(x\)-degree}.
\end{equation}
In particular \(1+t\) is the exact input denominator. With
\(B=(1+t)F\), we have
\(\widehat B(x,-1)=E(Z;x,-1/x)\) with highest term \(b x^{d-3}\).

By Proposition~\ref{prop:cycle}, Lemma~\ref{lem:res} applies to
the geometric invariant. There are no poles at roots of unity of
odd order. For \(m=2k\),
a polar Adams index is \(j\equiv k\bmod 2k\), and
\begin{equation}\label{eq:mainres}
 \left.(1+t^k)^q\widehat S_n(x,t)\right|_{t=\zeta}
 =\frac{E(Z;x^k,-x^{-k})^q}{k^q q!}\widehat S_r(x,\zeta).
\end{equation}
By Lemma~\ref{lem:top}, the highest term of the last factor is
\(\binom{c+r-1}{r}\zeta^r x^{r(d-2)}\), including the case \(r=0\).
Since \(qk(d-3)+r(d-2)=n(d-2)-qk\), this yields
\eqref{eq:witness}. Every factor on its right is nonzero.
The coefficient with local parameter \(t-\zeta\) is obtained from
\eqref{eq:mainres} by multiplying by \((-\zeta/k)^q\).
The localization argument of Section~\ref{sec:formal} now proves
\eqref{eq:D}.
\end{proof}

\subsection*{Clearing the denominator after taking the symmetric power}
For a nonempty smooth projective variety \(V\), the product of a resolution
with \(V\) gives
\(\Est(\Sym^n Y_{0,d}\times V)=S_n(Y_{0,d})E(V)\).
Thus the product has polynomial stringy \(E\)-function exactly when
\(D_n(uv)\) divides \(E(V;u,v)\) (since \(D_n\) is the reduced
denominator of \(S_n(Y_{0,d})\) in the UFD \(\Q[u,v]\)). We call this clearing \(D_n\).

\begin{corollary}\label{cor:degree}
Write \(\operatorname{odd}(j)\) for the largest odd divisor of \(j\).
Then
\[
 \deg D_n=n(n+1)-\sum_{j=1}^n\operatorname{odd}(j).
\]
If a nonempty smooth projective variety \(V\) clears \(D_n\),
then \(\dim V\ge\deg D_n\).
\end{corollary}
\begin{proof}
With \(\varphi\) denoting Euler's totient, double counting gives
\(\deg D_n=\sum_{j\le n}\sum_{k\mid j}\varphi(2k)\).
For \(j=2^a b\) with \(b\) odd the inner sum is
\((2^{a+1}-1)b\), by multiplicativity and
\(\sum_{c\mid b}\varphi(c)=b\). Also \(D_n\) divides \(E(V)\),
so it divides the nonzero coefficient of \(x^0\) in \(E(V;x,t/x)\).
This is \(\sum_p h^{p,p}(V)t^p\), of degree \(\dim V\).
\end{proof}

\begin{theorem}\label{thm:minimum}
Among finite products of projective spaces clearing \(D_n\),
\(n\ge1\), the minimum dimension is \(n^2\). Up to permutation
and insertion of point factors the unique minimizer is
\[
 \prod_{b=1}^n \PP^{2b-1}.
\]
For \(n\ge2\) no single projective space clears \(D_n\).
\end{theorem}
\begin{proof}
Ignore point factors. In \(P_j(t)=(t^{j+1}-1)/(t-1)\), the factor \(\Phi_{2k}\)
occurs once if \(2k\mid j+1\) and otherwise is absent. This proves
the last assertion at \(k=1\). Any positive even-dimensional
factor can be deleted without affecting divisibility by \(D_n\)
(which cannot leave the empty product since \(\deg D_n\ge1\)).
For the remaining dimensions \(2b_i-1\) put
\(c_k=\#\{i:k\mid b_i\}\). Clearing is equivalent to
\(c_k\ge\lfloor n/k\rfloor\) for all \(k\ge1\). Since
\(\sum_{k\mid b}\varphi(k)=b\), the dimension is
\[
 \sum_i(2b_i-1)=c_1+2\sum_{k\ge2}\varphi(k)c_k .
\]
All weights are positive. The list \(b_i=i\) for \(1\le i\le n\) realizes
every lower bound simultaneously and has dimension \(n^2\).
Equality forces every \(c_k=\lfloor n/k\rfloor\), including \(c_k=0\)
for \(k>n\). Descending from \(k=n\) to \(1\), subtract from \(c_k\)
the multiplicities of \(2k,3k,\ldots\) already determined. This
recovers the multiplicity of \(k\) uniquely, hence it is one.
\end{proof}

\begin{corollary}\label{cor:smooth-minimum}
For \(n\ge1\), the minimum dimension of a nonempty smooth projective
variety clearing \(D_n\) is
\[
 \deg D_n=\sum_{s\ge0}\binom{\lfloor n/2^s\rfloor+1}{2}
 =\frac{2}{3}n^2+O(n).
\]
Writing \(m_s=\lfloor n/2^s\rfloor\), an optimal factor is
\(\prod_{s:\,m_s>0}\operatorname{LG}(m_s,2m_s)\).
\end{corollary}
\begin{proof}
Corollary~\ref{cor:degree} gives the lower bound.
Write \(\operatorname{LG}(m,2m)\) for the smooth projective variety of
maximal isotropic subspaces in a complex symplectic space \((V,\omega)\)
of dimension \(2m\), with \(\operatorname{LG}(0,0)=\mathrm{pt}\)
(and \(\operatorname{LG}(1,2)\cong\PP^1\)).
For \(m\ge1\), fix a nonzero vector \(e_1\in V\) and set
\(V'=e_1^\perp/\C e_1\).
The closed locus \(\{L:e_1\in L\}\) is isomorphic to
\(\operatorname{LG}(m-1,V')\) via \(L\mapsto L/\C e_1\).
On the open complement \(U=\{L:e_1\notin L\}\), maximal isotropy gives
\(L\not\subset e_1^\perp\), so
\(\pi(L)=((L\cap e_1^\perp)+\C e_1)/\C e_1\) defines a morphism
\(U\to\operatorname{LG}(m-1,V')\).
Choose \(f_1\in V\) with \(\omega(e_1,f_1)=1\), identify
\(V_0=\operatorname{span}(e_1,f_1)^\perp\cong V'\), and cover
\(\operatorname{LG}(m-1,V_0)\) by Zariski open charts
\(U_{M_0'}=\{L':L'\cap M_0'=0\}\) for Lagrangians \(M_0'\subset V_0\).
Using a Darboux basis \(e_2,\ldots,e_m,f_2,\ldots,f_m\) of \(V_0\) with
\(\omega(e_i,f_j)=\delta_{ij}\) and \(M_0'=\operatorname{span}(f_2,\ldots,f_m)\)
(empty when \(m=1\)), each \(L'\in U_{M_0'}\) has a unique basis
\(e_i(L')=e_i+\sum_{j=2}^m S_{ij}f_j\) (\(S_{ij}=S_{ji}\)).
For \(L\in\pi^{-1}(U_{M_0'})\) with \(\pi(L)=L'\), the subspace
\(L\cap e_1^\perp\) has a unique basis \(v_i=e_i(L')+a_i e_1\)
(\(2\le i\le m\)); normalizing \(\omega(e_1,v_1)=1\), subtracting
linear combinations of \(v_2,\ldots,v_m\) to eliminate its \(L'\)-part,
and imposing \(\omega(v_1,v_i)=0\) yields a unique
\(v_1=f_1+c e_1-\sum_{i=2}^m a_i f_i\in L\) with
\((c,a_2,\ldots,a_m)\in\mathbb A^m\).
This identifies \(\pi^{-1}(U_{M_0'})=\{L:L\cap(\C e_1\oplus M_0')=0\}\)
algebraically with \(U_{M_0'}\times\mathbb A^m\), so
\(U\to\operatorname{LG}(m-1,V')\) is a Zariski-locally trivial
\(\mathbb A^m\)-bundle. Additivity of \(E\) and induction on \(m\) yield
\[
 E(\operatorname{LG}(m,2m);u,v)=\prod_{j=1}^m(1+t^j)
\]
(agreeing with the Schubert-cell indexing by strict partitions with
parts at most \(m\); see \cite[Chapter~6]{FP}).
Since \(1+t^j=(t^{2j}-1)/(t^j-1)\) is squarefree, only even-index
cyclotomic polynomials occur, and \(\Phi_{2k}(t)\) divides \(1+t^j\)
precisely when \(j/k\) is an odd integer. Because
\(\lfloor m_s/(2k)\rfloor=\lfloor\lfloor m_s/2\rfloor/k\rfloor
=\lfloor m_{s+1}/k\rfloor\), the multiplicity of \(\Phi_{2k}(t)\) in
the \(s\)-th factor is \(\lfloor m_s/k\rfloor-\lfloor m_{s+1}/k\rfloor\).
Telescoping over \(s\ge0\) gives \(\lfloor n/k\rfloor\); as both
polynomials are monic, the product has \(E\)-polynomial exactly
\(D_n(t)\) and dimension \(\sum_{s\ge0}\binom{m_s+1}{2}=\deg D_n\).
Finally, for every real \(x\ge0\) one has
\(x^2-x\le\lfloor x\rfloor(\lfloor x\rfloor+1)\le x^2+x\), hence
\(\bigl|\binom{\lfloor x\rfloor+1}{2}-x^2/2\bigr|\le x/2\).
Summing at \(x=n/2^s\) over \(s\ge0\) yields
\(\bigl|\deg D_n-\frac{2}{3}n^2\bigr|\le n\).
\end{proof}

For \(n=3,4,5,6\), the smooth projective minima are \(7,14,19,28\),
whereas the projective-space products require \(9,16,25,36\).
At \(n=3\) one can also use a quadric. For a smooth quadric
\(Q^j\) of even dimension \(j\ge2\), the complement of a tangent
hyperplane section is \(\mathbb A^j\). The section consists of the
vertex and a line bundle over \(Q^{j-2}\). Thus
\(E(Q^j)=t^j+1+tE(Q^{j-2})\), starting with \(E(Q^0)=2\).
For \(n=3\) we obtain
\[
 E(\PP^1\times Q^6)=(1+t)(P_6(t)+t^3)
 =\Phi_2(t)^3\Phi_4(t)\Phi_6(t)=D_3(t).
\]
The product has dimension \(7<9\) and attains the bound of
Corollary~\ref{cor:degree} in this case. Clearing the denominator
is a divisibility condition and does not by itself force negativity for
arbitrary factors; in Section~\ref{sec:sign} we show that every
connected Hodge-diagonal smooth projective clearing factor---including
these minimizers and \(\PP^1\times Q^6\)---yields an explicit negative
stringy Hodge number.

\section{Specialization of the Hodge variables}\label{sec:ray}

The leading Laurent monomial in \eqref{eq:witness} detects a pole
with \(x\) free. After specialization, other powers of \(x\) might
cancel it. We prove nonvanishing on a family of rays by evaluating
the whole residual coefficient at one root in each conjugacy class.

\begin{theorem}\label{thm:ray}
For the varieties \(Y_{0,d}\) of Theorem~\ref{thm:main}, every
\(\lambda\in\Q_{>0}\) and \(n\ge1\) satisfy
\[
 \den S_n(Y_{0,d};\lambda y,y/\lambda)
       =\prod_{k=1}^n\Phi_{4k}(y)^{\lfloor n/k\rfloor}.
\]
The specialization \(S_n(Y_{0,d};u,1)\) is polynomial for every \(n\).
\end{theorem}
\begin{proof}
Put \(d=2h_0\) and \(t=y^2\). Write \(w(\lambda)\) and \(b_Z(\lambda)\)
for the sums of \(h^{p,q}_{\pr}\lambda^{p-q}\) over middle primitive
cohomology of \(W\) and \(Z\), respectively. By Hodge symmetry and
the extremal bidegrees in \eqref{eq:two}, for \(\lambda>0\) we have
\[
 w(\lambda)\ge c(\lambda^{d-2}+\lambda^{2-d})\ge2c,\qquad
 b_Z(\lambda)\ge b(\lambda^{d-3}+\lambda^{3-d})>0 .
\]
The primitive parts in \(E(W)\) and \(E(Z)\) on this ray are
\(y^{d-2}w(\lambda)\) and \(-y^{d-1}b_Z(\lambda)\).
Using \(P_{d-1}(t)=(1+t)P_{h_0-1}(t^2)\), \eqref{eq:seed} becomes
\begin{equation}\label{eq:ray}
 \begin{split}
 G_\lambda(y)&:=t^{-h_0} F(\lambda y,y/\lambda)\\
 &= w(\lambda)+\frac{b_Z(\lambda)}{y+y^{-1}}
    +t^{-h_0}\left(P_d(t)+\sum_{i=1}^{h_0-1}t^{2i}\right).
 \end{split}
\end{equation}
The last summand is real on the unit circle by reciprocity, with
absolute value at most \(3h_0\). We have
\(2c\ge2\binom{2d-2}{2}>3h_0\) for \(d\ge4\).

Take \(\xi=\exp(\pi i/(2k))\). For \(1\le j<k\),
\(G_{\lambda^j}(\xi^j)>0\) since \(\cos(j\pi/(2k))>0\).
At \(j=k\), \(y^k+y^{-k}\) has a simple zero at \(\xi\), and
\(b_Z(\lambda^k)>0\) gives a genuine simple pole.
Replacing \(z\) by \(z t^{-h_0}\) in \eqref{eq:cycle} gives
\[
 \sum_{r\ge0} t^{-h_0r}S_r(Y_{0,d};\lambda y,y/\lambda)z^r
 =\exp\left(\sum_{\ell,j\ge1}
        G_{\lambda^j}(y^j)z^{\ell j}/j\right).
\]
For \(0\le r<k\), only \(j<k\) occurs in degree \(r\), and every
summand from the exponential expansion is positive at \(\xi\).
In particular the residual coefficient cannot vanish. The degree
argument in Lemma~\ref{lem:res}
therefore gives exact order \(\lfloor n/k\rfloor\) at \(\xi\).
Rationality of \(\lambda\) gives the same order at all conjugates.
Since \(\Phi_{2k}(y^2)=\Phi_{4k}(y)\), \eqref{eq:D} excludes any
other denominator factors.

Finally \(E(Z;-1,1)=0\). The ambient term \(P_{d-1}(-1)\) is zero
and the odd middle terms cancel in Hodge-symmetric pairs.
Thus \(F(u,1)\) is polynomial by \eqref{eq:seed}, as is every
\(F(u^j,1)\) in \eqref{eq:cycle}.
\end{proof}

\begin{example}[The quartic input]
For \(Y_{0,4}\), \(Z\) is a cubic threefold with
\(h^{2,1}(Z)=5\), and \(W\) is a surface of type \((3,4)\) with
\(h^{2,0}(W)=15\). These are \(b,c\) in Theorem~\ref{thm:main}.
Writing \(H\) for the hyperplane class, the tangent sequence gives
\(c_2(W)=(10-5\cdot7+7^2-12)H^2=12H^2\) by expanding
\((1+H)^5/((1+3H)(1+4H))\).
Thus \(\chi_{\mathrm{top}}(W)=12\cdot12=144\) and
\(h^{1,1}(W)=144-2-2\cdot15=112\).
Substitution in \eqref{eq:seed} gives
\[
 \widehat F(x,t)=P_4(t)+112t^2+15t(x^2+t^2/x^2)
              +\frac{5t^2(x+t/x)}{1+t}.
\]
The factor \(x+t/x\) becomes \(1+t\) at \(v=1\), whereas on a
ray it becomes \((\lambda+\lambda^{-1})y\).
\end{example}

\section{Surviving poles and negative stringy Hodge numbers}\label{sec:sign}
A nonzero leading polar coefficient is not a negative Hodge number.
Following \cite[Definition~3.8]{Bat}, when a projective Gorenstein
canonical variety \(X'\) has a polynomial stringy \(E\)-function
\(\Est(X';u,v)=\sum_{p,q} a_{p,q} u^p v^q\in\Z[u,v]\), its
\emph{stringy Hodge numbers} are defined by
\[
 h_{\mathrm{st}}^{\,p,q}(X'):=(-1)^{p+q} a_{p,q}.
\]
More generally, for a rational function regular at \((u,v)=(0,0)\)
with Taylor expansion \(\sum_{p,q\ge0} a_{p,q}u^pv^q\), we call
\((-1)^{p+q} a_{p,q}\) its \emph{Hodge-signed Taylor coefficients}.
To distinguish poles from negative Hodge numbers, we first retain the
denominator and expand at the origin, and then clear the denominator
by taking a product with a smooth projective variety.

\begin{theorem}[An explicit negative coefficient]\label{thm:negative}
Fix even \(d\ge4\), \(n\ge1\), and the discrepancy-one seed
\(Y_{0,d}\). Let \(b,c\) have the values in Theorem~\ref{thm:main},
and put \(i=n(d-2)-1\) and \(C_{n,d}=b\binom{c+n-2}{n-1}\).
Then the entire coefficient row of Hodge difference \(i\) is
\begin{equation}\label{eq:signrow}
 [x^i]\,S_n(Y_{0,d};x,t/x)= C_{n,d}\frac{t^{n+1}}{1+t}.
\end{equation}
Consequently, prior to clearing, the nonzero Hodge-signed Taylor
coefficients in that row are \(-C_{n,d}(-1)^j\) at
\((p,q)=(n(d-1)+j,n+1+j)\), \(j\ge0\).
If \(V\) is a nonempty connected smooth projective variety with
Hodge-diagonal \(E(V;u,v)=A(t)\) divisible by \(D_n(t)\), then
\(X_V=\Sym^n Y_{0,d}\times V\) is projective Gorenstein canonical with
\(\Est(X_V;u,v)\in\Z[u,v]\) and
\begin{equation}\label{eq:negativehodge}
 h_{\mathrm{st}}^{\,n(d-1),\,n+1}(X_V)
 =h_{\mathrm{st}}^{\,n+1,\,n(d-1)}(X_V)
 =-C_{n,d}<0 .
\end{equation}
In particular this applies to the minimum-dimensional smooth
projective clearing factor of Corollary~\ref{cor:smooth-minimum}.
\end{theorem}

\begin{proof}
Use the cycle series \eqref{eq:cycle} with \(v=t/x\), and substitute
\(w=x^{d-2}z\) and \(\varepsilon=x^{-1}\).
A term in the exponent with indices \(\ell,j\) coming from
\([x^{d-2-k}]\widehat F\) (\(k\ge0\)) has \(\varepsilon\)-degree
\(\Delta=(\ell-1)j(d-2)+jk\ge0\). Since \(d-2\ge2\) and \(j\ge1\),
we have \(\Delta=0\) precisely when \(\ell=1,k=0\) (for all \(j\ge1\)),
and \(\Delta=1\) precisely when \(\ell=1,j=1,k=1\).
By \eqref{eq:two}, the exponent in \eqref{eq:cycle} therefore splits as
\[
 A_0(t,w)+\varepsilon A_1(t,w)+\varepsilon^2 A_{\ge2}(t,w,\varepsilon),
 \qquad
 A_0=c\sum_{j\ge1}\frac{(tw)^j}{j},\qquad
 A_1=\frac{bt^2w}{1+t}.
\]
Extracting \([\varepsilon^1]\exp(A_0+\varepsilon A_1+\varepsilon^2 A_{\ge2})
=A_1\exp(A_0)=\frac{bt^2w}{1+t}(1-tw)^{-c}\) and taking the coefficient
of \(w^n\) (since \(w^n\varepsilon=x^iz^n\)) proves \eqref{eq:signrow}.
In the substitution \(u=x,v=t/x\) a monomial \(u^pv^q\) becomes
\(x^{p-q}t^q\), so the coefficient of \(t^{n+1+j}\) in row \(i\) lies
at \((p,q)=(i+n+1+j,n+1+j)=(n(d-1)+j,n+1+j)\), where
\(p+q=nd+1+2j\) is odd since \(d\) is even. Expanding
\((1+t)^{-1}=\sum_{j\ge0}(-1)^j t^j\) and multiplying by \((-1)^{p+q}=-1\)
gives the stated Hodge-signed Taylor coefficients.

By Proposition~\ref{prop:cycle} and the hypotheses on \(V\) (irreducible
since it is connected and smooth), \(X_V=\Sym^n Y_{0,d}\times V\) is
irreducible, projective, and Gorenstein canonical, with
\(\Est(X_V;u,v)=A(t)S_n(Y_{0,d};u,v)\in\Q[u,v]\). On a scheme log
resolution of \(X_V\), \eqref{eq:bat} writes \(\Est(X_V)\) as a quotient
of an element of \(\Z[u,v]\) by a product of monic polynomials
\(P_{a_r}(t)\in\Z[t]\) (primitive in \(\Z[u,v]\)), so Gauss's lemma
gives \(\Est(X_V)\in\Z[u,v]\). Multiplication by \(A(t)\) preserves
Hodge-difference rows. Since \(n\ge1\), \(1+t=\Phi_2(t)\) divides
\(D_n(t)\) and hence \(A(t)\), so \(A(t)/(1+t)\in\Z[t]\) has constant
term \(A(0)=h^{0,0}(V)=1\). Thus \([t^{n+1}][x^i]\Est(X_V)=C_{n,d}\),
and odd parity \(nd+1\) gives \(h_{\mathrm{st}}^{\,n(d-1),\,n+1}(X_V)=-C_{n,d}\).
Since \(E(W)\) and \(E(Z)\) are symmetric in \((u,v)\), \eqref{eq:seed}
and \eqref{eq:cycle} imply \(\Est(X_V;u,v)=A(uv)S_n(u,v)\) is symmetric
in \((u,v)\), yielding the transpose in \eqref{eq:negativehodge}.
Finally, \(\prod_{s:\,m_s>0}\operatorname{LG}(m_s,2m_s)\) in
Corollary~\ref{cor:smooth-minimum} is connected (since
\(h^{0,0}=E(\,\cdot\,;0,0)=D_n(0)=1\)) and Hodge-diagonal with
\(E\)-polynomial \(D_n(t)\).
\end{proof}

For \(d=4\), \(C_{n,4}=5\binom{n+13}{14}\).
For \(n=1,2,3\) the optimal clearing factors can respectively be
taken as \(\PP^1\), \(\operatorname{LG}(2,4)\times\PP^1\), and
\(\operatorname{LG}(3,6)\times\PP^1\) (or \(\PP^1\times Q^6\) at \(n=3\)).
The resulting dimensions are \(5,12,19\), with negative entries
\(-5,-75,-600\) at \((3,2),(6,3),(9,4)\), respectively. For general
forms, the \(n=1\) example lies in the previously known \(m=0\) product
family of \cite{Dais}. Here the symmetric power is formed \emph{before}
clearing; the new calculation is the row \eqref{eq:signrow} for all
\(n\). The Hodge-diagonal assumption is essential: for \(d=4,n=1\) and
\(V=\PP^1\times E_{\mathrm{ell}}\) with \(E_{\mathrm{ell}}\) an
elliptic curve, \(D_1(t)\mid E(V)=(1+t)(1-u-v+t)\), yet mixing from
adjacent rows gives \(h_{\mathrm{st}}^{3,2}(Y_{0,4}\times V)=+124\)
and removes all negative stringy Hodge numbers.

\begin{proposition}[Taylor sign changes in rows witnessing poles]\label{prop:poles-sign}
For \(Y_{0,d}\) and \(n\ge1\) as in Theorem~\ref{thm:main}, let
\(1\le k\le n\) and let \(\zeta\in\C^\times\) be a primitive
\(2k\)-th root of unity. Then the row
\(R_i(t)=[x^i]\,S_n(Y_{0,d};x,t/x)\) with
\(i=n(d-2)-k\lfloor n/k\rfloor\) has a pole of the full order
\(\lfloor n/k\rfloor\) at \(t=\zeta\), and its Hodge-signed Taylor
coefficients at \(t=0\) include infinitely many positive and
infinitely many negative terms.
\end{proposition}
\begin{proof}
The pole order at \(t=\zeta\) is given by \eqref{eq:D} and
\eqref{eq:witness}. Because \(D_n(uv)S_n(Y_{0,d};u,v)\in\Q[u,v]\) has
only nonnegative powers of \(v\), substituting \(u=x,v=t/x\) shows
\(R_i(t)\in D_n(t)^{-1}\Q[t]\subset\Q(t)\); in particular \(R_i(t)\) is regular at
\(t=0\) (since \(D_n(0)=1\)) and at \(t=1\) (since \(D_n(1)\ne0\)).
Put \(M=\operatorname{lcm}(2,4,\ldots,2n)\), a common multiple of the
multiplicative orders of all roots of \(D_n\). Every factor
\(\Phi_{2j}(t)\) (\(1\le j\le n\)) divides \(1-t^M\) and has
multiplicity \(\lfloor n/j\rfloor\le n\) in \(D_n\), so
\((1-t^M)^n R_i(t)\in\Q[t]\) is a polynomial. Expanding by the
binomial series in each residue class \(r\bmod M\) (\(0\le r<M\)) shows
that the Taylor coefficient of \(t^{\ell M+r}\) agrees for all
sufficiently large \(\ell\) with a polynomial \(f_r(\ell)\in\Q[\ell]\),
and the finitely many initial discrepancies contribute only a polynomial
in \(t\), regular at \(t=1\).

At least one \(f_r\) is nonzero, since otherwise \(R_i\) would be a
polynomial, contradicting its pole at \(\zeta\). Let
\(s=\max_r\deg f_r\ge0\), and let \(\alpha_r\in\Q\) be the coefficient
of \(\ell^s\) in \(f_r(\ell)\) (zero if \(\deg f_r<s\)). For every
\(s\ge0\), the series \(\sum_{\ell\ge0}\ell^s w^\ell\) has leading
singularity \(s!(1-w)^{-(s+1)}\) at \(w=1\). Setting \(w=t^M\) and
using \(t^r\to1\) as \(t\to1\), the sum of the residue series has a
pole of order \(s+1\) at \(t=1\) with leading coefficient
\(s!\sum_{r=0}^{M-1}\alpha_r\) in the parameter \(1-t^M\), unless
\(\sum_{r=0}^{M-1}\alpha_r=0\). Since \(R_i(t)\) is regular at \(t=1\),
these rational (hence real) coefficients \(\alpha_r\) sum to zero and
are not all zero, so some \(\alpha_{r_+}>0\) and some \(\alpha_{r_-}<0\).
Along row \(i\), \(p-q=i\) gives \(p+q=i+2q\equiv i\pmod2\), so
multiplying the entire row by its constant Hodge sign \((-1)^i\)
preserves infinitely many positive and infinitely many negative terms.
\end{proof}

The asymptotic sign-change argument in Proposition~\ref{prop:poles-sign}
does not by itself locate the first negative term in row \(i\). For
example, at \(d=4,n=2,k=1\) (\(i=2\)), the first four nonzero
Hodge-signed Taylor coefficients are \(+15,+15,+1710,+30\) at
\(q=1,2,3,4\) before the first negative entry \(-10\) appears at \(q=5\).

\section{Higher discrepancies}\label{sec:higher}
For smaller \(e\), we need a term of \(E(Z)\) that survives at
the zeros of \(P_{d-e}\), and a term of \(tE(W)\) of strictly
higher \(x\)-degree for Lemma~\ref{lem:top}. The first nonzero
primitive Hodge group can move away from the outermost bidegree.

\begin{lemma}\label{lem:hodge}
For \(2\le e<d\), put
\[
 p=\left\lfloor d/e\right\rfloor,\qquad
 Q=\left\lfloor (d+1)/(e+1)\right\rfloor-1,\qquad
 s=(p+1)e-d-1,\qquad H=(Q+2)(e+1)-d-2.
\]
For \(Z\) the primitive middle Hodge numbers with second index less
than \(p\) vanish, and
\[
 h^{d-1-p,p}_{\pr}(Z)=\binom{d+s}{d}-(d+1)\ind_{s=e-1}.
\]
This is positive for \(e\ge3\). For \(W\) the primitive middle
Hodge numbers with second index less than \(Q\) vanish, and
\[
 c_W:=h^{d-2-Q,Q}_{\pr}(W)
   =\sum_{i=0}^{\min(Q,H)}\binom{d+H-i}{d}
               -(d+2)\ind_{H=e}>0 .
\]
\end{lemma}

\begin{proof}
For a smooth complete intersection \(V\subset\PP^d\) of dimension \(N\)
and multidegree \((f_1,\ldots,f_j)\), set \(L=[\OO_{\PP^d}(-1)]\).
In the Grothendieck ring use the exterior-power series of the Euler
and conormal sequences, then the Koszul resolution of \(\OO_V\).
With \(\chi_{\PP^d}\) applied coefficientwise, this gives
\begin{equation}\label{eq:chi}
 \sum_i\chi(V,\Omega_V^i)y^i
 =\chi_{\PP^d}\left(\frac{(1+yL)^{d+1}}{1+y}
                 \prod_{\nu=1}^j\frac{1-L^{f_\nu}}{1+yL^{f_\nu}}\right).
\end{equation}
For \(0\le i\le N\) expand the coefficient of \(y^i\) as a
formal polynomial in \(L\) before evaluating in the Grothendieck
ring. Its constant term contributes \((-1)^i\).
By weak Lefschetz, duality and Hodge symmetry, the remaining
contribution is \((-1)^{N-i}h^{N-i,i}_{\pr}(V)\).
We have \(\chi_{\PP^d}(L^b)=0\) for \(1\le b\le d\), and
\(\chi_{\PP^d}(L^b)=(-1)^d\binom{b-1}{d}\) for \(b\ge d+1\).

For \(Z\) the maximal exponent of \(L\) at \(y^i\) is \((i+1)e\).
It first reaches \(d+1\) at \(p\), with excess \(s\in[0,e-1]\).
The maximal term has sign \((-1)^{p+1+d}=(-1)^{d-1-p}\) after
applying \(\chi_{\PP^d}\).
In that degree, moving one \(y\) from \((1+yL^e)^{-1}\) to the
numerator costs \(e-1\) powers of \(L\), with opposite sign and
multiplicity \(d+1\). Omitting \(L^e\) in \(1-L^e\) or using
\((1+y)^{-1}\) costs \(e\). This gives precisely the stated
correction. When \(e\ge3\) and \(s=e-1\), the binomial is at least
\(\binom{d+2}{d}>d+1\).

For \(W\) the maximum is \(2e+1+i(e+1)\), first reaching \(d+1\)
at \(Q\) with excess \(0\le H\le e\). The two Koszul factors now
give sign \((-1)^{Q+d}=(-1)^{d-2-Q}\) after applying \(\chi_{\PP^d}\).
At \(i=Q\), moving \(i'\) of the \(Q\) factors of \(y\) from
\((1+yL^{e+1})^{-1}\) to \((1+yL^e)^{-1}\) costs \(i'\) with no sign
change. This gives the displayed sum. The only further possibilities
occur at \(H=e\), when one can either omit \(L^e\) from the Koszul
numerator or take one \(yL\) from \((1+yL)^{d+1}\).
Here \(Q\ge1\), since \(e<d\) and \(e+1\) divides \(d+1\).
These two terms have opposite sign to the maximal term and total
multiplicity \(1+(d+1)\). All other choices cost more than \(H\).
Positivity follows from \(\binom{d+e}{d}>d+2\) in the corrected case.
\end{proof}

\begin{theorem}\label{thm:general}
For every \(X_{d,e}\) as in Section~\ref{sec:intro}, put \(a=d-e\) and
\(g_m=\gcd(m,a+1)\). For \(n\ge1\),
\begin{equation}\label{eq:general}
 \den S_n(X_{d,e})=
 \prod_{\substack{2\le m\le (a+1)n\\ g_m>1}}
     \Phi_m(t)^{\lfloor n g_m/m\rfloor}.
\end{equation}
\end{theorem}
\begin{proof}
For \(e\ge3\), \(d-1-2p>0\) since \(d\ge4\) is even and
\(p\le\lfloor d/3\rfloor\).
By Lemma~\ref{lem:hodge} the term of highest \(x\)-degree in
\(E(Z;x,t/x)\) is
\(-h^{d-1-p,p}_{\pr}(Z)t^p x^{d-1-2p}\),
with the minus sign from the odd middle degree.
For \(e=2\), the odd-dimensional quadric has \(E(Z)=P_{d-1}(t)\)
(also by the lemma and symmetry). At a nontrivial \((d-1)\)-st
root of unity, \(P_{d-2}=0\) and \(t^{d-1}=1\), so \(E(Z)=1\).
In both cases \(E(Z;x,t/x)\) is
nonzero at every zero of \(P_a\). Since \(-tP_{a-1}=1-P_a\),
\eqref{eq:seed} has exact denominator \(P_a\).

Now \(0\le Q\le p-1\) and \(Q\le\lfloor(d+1)/3\rfloor-1\).
Consequently \(\Gamma=d-2-2Q>\max(0,d-1-2p)\).
The highest term of \(\widehat F\) comes from \(tE(W)\) and is
\(+c_W t^{Q+1}x^\Gamma\) since \(d-2\) is even.
Apply Lemmas~\ref{lem:res} and~\ref{lem:top}.
Only \(m\le(a+1)n\) can occur since \(m/g_m\le n\).
\end{proof}

\section{Limits of the hypotheses}\label{sec:limits}
The smoothness of the projectivized tangent cone in Section~\ref{sec:intro}
ensures that the first blowup is already a log resolution. The
following quartic illustrates the effect of a second exceptional divisor.

\begin{example}[An isolated singularity with a nodal tangent cone]
In dimension four take
\[
 g=x_0\sum_{i=1}^4 x_i^2+\sum_{i=1}^4 x_i^3
\]
and a general quartic \(h\) nonzero at \(p=[1:0:\cdots:0]\in\PP^4\).
Here \(Z=V(g)\) has just one singularity, a node at \(p\).
Indeed the partials force \(x_i=0\) or \(-2x_0/3\), and
\(\sum x_i^2=0\) then forces all four to vanish. Bertini gives
a smooth \(W\) avoiding \(p\). As in Proposition~\ref{prop:seed},
\(X=V(sg+h)\) is a normal Gorenstein hypersurface singular only
at the vertex. Its first blowup \(M\) is smooth by the same fibre
argument.
Its exceptional divisor \(Z\) has discrepancy one and is nodal.
Indeed near \(p\) we may take \(s=1\) and solve
\(\rho=-g/h\), so \(Z\) has multiplicity two in the smooth \(M\).

Blow up \(p\) in \(M\). The strict transform of \(Z\) is smooth
and meets the new \(\PP^3\) transversely in the smooth tangent
quadric \(Q^2\). Indeed after dividing by the square of a local
exceptional coordinate the leading equation cuts a smooth quadric
on that exceptional divisor. The new discrepancy is \(3+2=5\).
Both discrepancies are positive, so \(X\) is terminal.
On this log resolution the new divisor contributes \(P_3-E(Q^2)\)
on its open stratum and \(E(Q^2)/P_1\) on the intersection, both
weighted by \(1/P_5\). Thus
\[
 \Est(X)=E(M\setminus Z)+\frac{E(Z\setminus\{p\})}{P_1}
           +\frac{P_3-t E(Q^2)/P_1}{P_5}.
\]
The last quotient is \((1+t^3)/P_5=1/P_2\).
Projection from \(p\) gives
\[
 E(Z\setminus\{p\})=P_3-(1+t)^2+tE(C),
 \qquad C=V\left(\sum_{i=1}^4 x_i^2,\sum_{i=1}^4 x_i^3\right)
 \subset\PP^3.
\]
Indeed there is one point off the quadric, no point on the quadric
away from \(C\), and an affine line over \(C\), locally trivially.
The curve is smooth since dependent gradients would force all nonzero
coordinates equal, contradicting the quadratic equation. It has genus
four by adjunction, so the displayed polynomial at \(t=-1\) equals
\(4(x-x^{-1})\). The exact denominator is \(\Phi_2\Phi_3\)
already at \(n=1\).
\end{example}

\begin{samepage}
\paragraph{Small dimensions.}
For \(d=2,\ e=d-1=1\) the vertex is smooth and the transverse
construction gives a smooth quadric. At \(d=3,\ e=2\), the quadric
\(Z\) has \(E(Z)=(1+t)^2\) and \(W\) is a genus-four curve by
adjunction. The same blowup calculation as in \eqref{eq:seed}
gives \(F=P_3(t)-4t(u+v)\), so the pole cancels already in \(F\).
For odd \(d\ge3\) the transposition over a doubled smooth point
acts on a local volume form by \(-1\), and the shift \(d/2\)
is half-integral. To see the effect on the square for \(d=3\),
descend the \emph{square} of the volume form as in the proof of
Proposition~\ref{prop:cycle}. This makes \(2K_T\) Cartier and
gives the same log pullback equality after division by two.
The comparison of log pairs still gives klt singularities, and
the two sectors give \eqref{eq:square} in the fractional Tate
extension \cite[\S3.8]{Yas}. Because \((F(u,v)^2+F(u^2,v^2))/2\in\Q[u,v]\),
\(F\ne0\), and \(t=uv\) is not a square in \(\Q(u,v)\), the term
\(t^{3/2}F\)---and hence \(S_2\) itself---lies outside \(\Q(u,v)\).
For \(n=0\) the denominator is the empty product \(1\).\par
\end{samepage}

\paragraph{Computations.}
Exact arithmetic confirms \(\deg D_n=1,4,7,14,19,28,35,50\)
(\(1\le n\le8\)). Five accompanying scripts check: (1)~\eqref{eq:chi},
logarithmic differentiation of \eqref{eq:cycle}, and \eqref{eq:res}
modulo cyclotomic polynomials; (2)~independent array sums \eqref{eq:array}
from Chern numbers on the diagonal and one non-diagonal ray;
(3)~local \((t-\zeta)\)-coefficients for squares and cubes and
Theorem~\ref{thm:minimum} through \(n=7\); (4)~\(1+t^j\) factorizations,
\(\prod E(\operatorname{LG}(m_s,2m_s))=D_n(t)\) (\(n\le32\)), and
Corollaries~\ref{cor:degree} and~\ref{cor:smooth-minimum} (\(n\le512\));
(5)~Theorem~\ref{thm:negative} (\eqref{eq:signrow}, \(\Z[u,v]\)-integrality,
Hodge symmetry, Poincar\'e duality, \eqref{eq:negativehodge},
\(\PP^1\times Q^6\), elliptic-curve counterexample) and
Proposition~\ref{prop:poles-sign} (quasi-polynomials and delayed first
negative term). These finite checks do not prove the geometric comparison.

\paragraph{AI disclosure.}
ChatGPT, Codex and Gemini assisted with derivations, verification code and drafting.

\end{document}